\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,textwidth=156mm,textheight=240mm,centering,headsep=7mm]{geometry}
\usepackage{amssymb,booktabs}
\usepackage[hidelinks]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\Z}{\mathbb Z}
\newcommand{\den}{\operatorname{den}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\source}{\texttt{nero-oss}}
\newcommand{\cost}{\mathcal C}
\newcommand{\EE}{\mathcal E}
\allowdisplaybreaks[1]
\hypersetup{pdfauthor={MoZiling8},pdftitle={Integral first-order readings on exponentially many nonintegral Collatz cycles}}
\begin{document}
\title[Integral readings on nonintegral Collatz cycles]{Integral first-order readings on exponentially\\ many nonintegral Collatz cycles}
\author{MoZiling8}
\date{December 30, 2026. Research preprint, v1.0.0}
\begin{abstract}
The counterexample of nero-oss disproves single-tag detection for
rational Collatz cycles. We retain the nine local patterns and
the correlation identity of nero-oss and vary the auxiliary sign word. The reduced denominator of all
first-order readings depends only on the length and weight of the
auxiliary word. We compute it by a congruence with fixed modulus.
On a sequence of periods $n$ this gives at least
$2^{n/(8\,334\,900)-o(n)}$ primitive cycles up to rotation, each
nonintegral with all readings integral. For a two-run subfamily we
also determine the least number of powers in a cyclic factorization
with sublinear total length of bases and connectors. It is
$1\,190\,700$ for this family.
\end{abstract}
\maketitle

\section{The question and the results}

On rationals with odd denominator, write $s(z)\in\{0,1\}$ for
the residue modulo two. The shortcut Collatz map takes $z$ to
$(3^{s(z)}z+s(z))/2$. For a positive rational cycle $(z_i)$ of
least period $n$, put $s_i=s(z_i)$ and read subscripts cyclically.
Its first-order readings are
\[
 R=\sum_{i=0}^{n-1}z_i,\qquad
 R_t=\sum_{i=0}^{n-1}z_i s_{i+t}\quad(0\le t<n).
\]
Write $Q$ for the common reduced denominator of the states,
$Q_0=\den R$ and $Q_1=\lcm(Q_0,\den R_0,\ldots,\den R_{n-1})$.
Problem FC6 of \cite{FC} asked whether $Q>1$ forces $Q_1>1$.
The accepted Lean proof of \source\ \cite{Nero} gives a counterexample.
We ask how many such cycles the same table produces.

Let $\EE(n)$ count cycles up to rotation with $Q>1$ and $Q_1=1$.
Throughout set
\begin{equation}\label{eq:constants}
 m=6075\cdot49=297675,\quad B=4^{7m}+3^{7m},\quad d_0=B/2401.
\end{equation}
We verify below that $d_0$ is an odd integer prime to $m$.

\begin{theorem}\label{th:many}
Let $q$ run through the positive integers prime to $2m$. Put
$d=qd_0$, $N=11d$ and $n=28mN$. There is an explicit integer
$D_*$ with $379\mid D_*\mid d_0$, independent of $q$, for which
the construction below gives
\[
 (1+o(1))\,\frac{2^N}{D_*N}
\]
distinct cycles counted by $\EE(n)$ as $q\to\infty$. In particular,
\[
 \limsup_{n\to\infty}\frac{\log_2(1+\EE(n))}{n}
 \ \ge\ \frac{1}{28m}=\frac{1}{8\,334\,900}.
\]
\end{theorem}

We also consider the factorization model of \cite{Five}. Allow cyclic
rotation of a binary word before writing
\begin{equation}\label{eq:cost}
 s=U_1^{a_1}E_1\cdots U_\ell^{a_\ell}E_\ell,\qquad
 \cost=\sum_{j=1}^{\ell}(|U_j|+|E_j|).
\end{equation}
Each $U_j$ is nonempty, $a_j\ge1$ is integral and each connector
$E_j$ may be empty. The cost is in bits. Even identical bases in
different positions are charged separately. All data except $\ell$
may vary along a sequence.

\begin{theorem}\label{th:blocks}
For every $q$ of Theorem~\ref{th:many}, a particular cycle counted by
$\EE(n)$ comes from the sign word consisting of $6d$ pluses followed
by $5d$ minuses. On this sequence the least fixed $\ell$ allowing
$\cost=o(n)$ is $4m=1\,190\,700$. More precisely, $4m$ powers suffice
with $\cost<224m^2$, whereas every decomposition with $\ell<4m$ satisfies
\[
                 (28m+1)\cost>70d .
\]
\end{theorem}

A single example cannot decide an asymptotic question about~\eqref{eq:cost}.
Theorem~\ref{th:blocks} rules out extending the lower bound
$\liminf(\log_2 Q_1)/n\ge 1/\ell$ of \cite{Five} from $\ell\le5$
to every fixed $\ell$. It does not identify the smallest possible
$\ell$ across all families. For the state denominator on this sequence,
\cite[Theorem~1]{State} gives $\liminf(\log_2 Q)/n\ge 1/(4m)$.

\subsection*{Attribution and related work}
The first counterexample, the nine patterns, their correlation
identity, the use of a further period and the mask for proving
primitivity are due to \source\ \cite{Nero}. The case $q=1$ of
Theorem~\ref{th:blocks} is that example. In particular, the algebra
which removes the autocorrelation of the auxiliary word is already
present in the lemmas \texttt{mixCore} and \texttt{mixCorr} of \cite{Nero}.
Our use of multiples of $d_0$ is a short consequence of that mechanism.
The results here concern the exact remaining denominator, the number
of primitive cycles after rotations are identified, and the minimum
in~\eqref{eq:cost}.

Rational cycle coding goes back to Lagarias \cite{Lag}.
The product formula for complementary pairs was given in
\cite{Run,Count}. The upper bounds on exceptional proportions in
\cite{Count} permit exponentially many exceptions. Our count is a
lower bound for that problem. Counting aperiodic necklaces by weight
is classical \cite{RS}. A related string problem minimizes the number
of repetitions, allowing a partial last copy in each repetition
\cite{Rep}. Here the cost of all bases and the arbitrary connectors
is essential.

\section{The paired-word formula}

We recall the reduction, with the sign convention of \cite{Nero}.
Given $e_j\in\{1,-1\}$ with $e_{j+h}=-e_j$, encode each positive
sign by $10$ and each negative sign by $01$ over $2h$ signs.
This gives $4h$ bits of weight $2h$. It determines a unique positive
rational cycle, possibly read repeatedly. Indeed the map over one lap
is affine with slope $3^{2h}/2^{4h}<1$ and positive constant term.
Its fixed point has denominator dividing $2^{4h}-3^{2h}$.
The same holds for each rotation. Reducing
$2z_{i+1}=3^{s_i}z_i+s_i$ modulo two recovers each bit.
The denominators are equal since they are prime to six.

\begin{lemma}\label{le:pair}
Put $A=4^h+3^h$ and
\[
 P=\sum_{j<h}e_j4^j3^{h-1-j},\qquad
 P^*=\sum_{j<h}e_j3^j4^{h-1-j}.
\]
Using all $4h$ bits for the readings gives
\[
 Q=\frac{A}{\gcd(A,P)}>1,\qquad
 Q_0=Q_1=\frac{A}{\gcd(A,PP^*)}.
\]
\end{lemma}
\begin{proof}
For $X_j=2z_{2j}-3$, the two-bit map gives
$4X_{j+1}=3X_j-e_j$. Periodicity implies $X_{j+h}=-X_j$,
so $X_0=P/A$. The integer $P$ is odd with
$|P|\le 4^h-3^h<A$. Centering preserves the odd denominator.

Modulo $Q$ normalize $Qz_i$ by the unit $Qz_0$.
Writing $r=3/4$ gives successive weights $r^j$ and
$(1+e_j/2)r^j$ in pair $j$, with $r^h=-1$. Put
$S=\sum_{j<h}r^je_j=4^{1-h}P^*$. Pairing blocks $j$ and $j+h$
gives total weight $S$. At shift $2l$ the combined tagged
contribution is $r^je_j/2$ and at shift $2l+1$ it is
$r^j(e_j/2-e_{j+l}+e_{j+l+1})$.
Since $r^je_j$ has period $h$, the corresponding sums are
$S/2$ and $(1/2-r^{-l}+r^{-l-1})S$.
Thus any multiplier clearing the total clears every tagged sum.
This gives $Q_1=Q_0=Q/\gcd(Q,P^*)$, as claimed.
\end{proof}

\section{The fixed table and a variable sign word}

Take an odd $N>1$ prime to $m$. Let $b=(b_i)_{i\bmod N}$ be any
word on $\{1,-1\}$, called the gate as in \cite{Nero}, and write
$k=\#\{i:b_i=1\}$. Set $h=7mN$. For $i\bmod m$, use
$i\bmod6075$ and $i\bmod49$ as coordinates in a rectangle.
Partition these coordinates in order from zero into rows of sizes
$(1325,2401,2349)$ and columns of sizes $(19,7,23)$. The cells are
numbered $0$ through $8$ in row-major order.

In Table~\ref{tab:seed} each entry of a pattern specifies
$G_i[t]+b_i W_i[t]$ for the indicated cell. Columns within a pattern
start at $t=0$. A symbol $+$ or $-$ means $b_i$ or $-b_i$,
respectively. The digits $1$ and $\bar 1$ denote constants $1$ and $-1$.
In particular, exactly one of $G_i[t]$ and $W_i[t]$ is nonzero.
Define
\begin{equation}\label{eq:stream}
 e_{7i+t}=(-1)^i(G_i[t]+b_iW_i[t]),\qquad 0\le t<7.
\end{equation}
Since $mN$ is odd, $e_{j+h}=-e_j$.

For $Z=G,W$ define the two integer evaluations
\[
 f_Z(i)=\sum_{t=0}^6 Z_i[t]3^{6-t}4^t,\qquad
 g_Z(i)=\sum_{t=0}^6 Z_i[t]4^{6-t}3^t .
\]
Use $F_Z(X)=\sum_{i<m}f_Z(i)X^i$ and
$H_Z(X)=\sum_{i<m}g_Z(i)X^i$.

\begin{table}[ht]
\caption{Patterns of \source\ \cite{Nero}, recoded with evaluations.}
\label{tab:seed}
\centering
\small
\begin{tabular}{c@{\quad}*{7}{c}@{\qquad}rrrr}
\toprule
Cell & $0$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $f_W$ & $g_W$ & $f_G$ & $g_G$\\
\midrule
$0$ &${-}$ & ${+}$ & ${-}$ & ${-}$ & ${-}$ & $\bar1$ & ${+}$&$-989$&$-5623$&$-3072$&$-972$\\
$1$ &${-}$ & $\bar1$ & ${+}$ & ${+}$ & ${-}$ & $\bar1$ & $\bar1$&$-9$&$-1360$&$-8140$&$-4773$\\
$2$ &${+}$ & $\bar1$ & ${-}$ & ${+}$ & ${+}$ & ${+}$ & ${-}$&$2441$&$5059$&$-972$&$-3072$\\
$3$ &${-}$ & ${+}$ & ${-}$ & ${-}$ & ${+}$ & $\bar1$ & $\bar1$&$-477$&$-3760$&$-7168$&$-1701$\\
$4$ &${-}$ & $\bar1$ & ${+}$ & ${+}$ & ${+}$ & $\bar1$ & ${-}$&$503$&$503$&$-4044$&$-4044$\\
$5$ &${+}$ & $\bar1$ & ${-}$ & ${+}$ & ${-}$ & $\bar1$ & ${+}$&$2953$&$2953$&$-4044$&$-4044$\\
$6$ &${+}$ & ${+}$ & ${+}$ & ${-}$ & $1$ & $\bar1$ & ${-}$&$-2827$&$7015$&$-768$&$324$\\
$7$ &${+}$ & $\bar1$ & ${-}$ & $\bar1$ & ${-}$ & ${-}$ & ${+}$&$-1847$&$253$&$-2700$&$-4800$\\
$8$ &${-}$ & ${-}$ & $1$ & $\bar1$ & ${+}$ & $\bar1$ & $\bar1$&$603$&$-5872$&$-7600$&$-1125$\\
\bottomrule
\end{tabular}
\end{table}

\begin{lemma}[Table identities of \source]\label{le:table}
For every integer $s$,
\begin{equation}\label{eq:zero}
                 \sum_{i\bmod m}f_W(i+s)g_W(i)=0.
\end{equation}
Moreover, $(F_W(1),H_W(1),F_G(1),H_G(1))$ equals
$49(1534925,0,-26326980,-13397805)$.
\end{lemma}
\begin{proof}
Every mixed rectangular difference of $f_W$ is zero, so it is
a sum of a row function and a column function. Each row of $g_W$
has sum zero with the column sizes as weights, and each column
has sum zero with the row sizes as weights. The coordinates are
independent since $\gcd(6075,49)=1$. A shift separately translates
them. Summing each part of $f_W(i+s)$ against $g_W(i)$ proves
\eqref{eq:zero}. The four totals follow by multiplying each entry
by the product of its row and column sizes.
\end{proof}

\section{An exact denominator with fixed modulus}

All evaluations below use $x=-(4/3)^7$. We may reduce fractions
with denominators supported on $2,3$ modulo $A$ or $B$. In
$\Z/B\Z$ define
\begin{align*}
 \alpha&=F_G(x)H_G(x^{-1}),\\
 \beta&=F_G(x)H_W(x^{-1})+F_W(x)H_G(x^{-1}).
\end{align*}
Gcds with $B$ are independent of the chosen integer representatives.

\begin{theorem}\label{th:transfer}
For every gate as above the denominator computed over $28mN$ bits is
\begin{equation}\label{eq:transfer}
 Q_1=\frac{B}{\gcd\bigl(B,N\alpha+(2k-N)\beta\bigr)}.
\end{equation}
For $N$ divisible by $d_0$ this is $D_*/\gcd(D_*,k)$, where
\[
                    D_*=\frac{B}{\gcd(B,\beta)},\qquad
                    379\mid D_*\mid d_0 .
\]
\end{theorem}

\begin{proof}
Set $u_i=f_G(i)+b_i f_W(i)$ and $v_i=g_G(i)+b_i g_W(i)$, both
periodic modulo $mN$. Grouping the terms of Lemma~\ref{le:pair}
in sevens gives
\[
 P=3^{h-7}\sum_{i<mN}u_i x^i,\qquad
 P^*=4^{h-7}\sum_{i<mN}v_i x^{-i}.
\]
We have $x^{mN}=1\bmod A$. Hence up to a unit the product is
$\sum_{s<mN}c_s x^s$ modulo $A$, with
$c_s=\sum_{i\bmod mN}u_{i+s}v_i$. For $Y,Z\in\{G,W\}$ put
$C_{YZ}(s)=\sum_{i\bmod m} f_Y(i+s)g_Z(i)$.
The Chinese remainder theorem separates $i\bmod m$ from $i\bmod N$.
The term multiplying $\sum_{i\bmod N}b_{i+s}b_i$ is $C_{WW}(s)=0$.
The rest is
\begin{equation}\label{eq:corr}
 c_s=N C_{GG}(s)+(2k-N)(C_{GW}(s)+C_{WG}(s)).
\end{equation}
In particular $c_s$ has period $m$, regardless of the order of the gate.

Put $T=\sum_{s<m}c_s x^s$. Splitting the full sum into $N$ copies
gives $T\sum_{j<N}x^{mj}$. Since $m,N$ are odd, the exact rational
identity
\begin{equation}\label{eq:geometric}
 \sum_{j<N}x^{mj}=\frac{1-x^{mN}}{1-x^m}
              =3^{-7m(N-1)}\frac{A}{B}
\end{equation}
holds, with $B\mid A$. Thus $PP^*$ is congruent to a unit times
$(A/B)T$ modulo $A$. For any positive integer $a$ this implies
\[
                   A\mid aPP^* \quad\Longleftrightarrow\quad B\mid aT .
\]
Here one may first clear the powers of 2 and 3 and then cancel
the common integer factor $A/B$ from the divisibility. No coprimality
between $B$ and $A/B$ is required. Modulo $B$ we have $x^m=1$,
so~\eqref{eq:corr} gives $T=N\alpha+(2k-N)\beta$. Taking the
least $a$ proves~\eqref{eq:transfer}.

Direct reduction gives
\[
 B\bmod(2401\cdot2m)=2401\cdot121567,\qquad
 \gcd(121567,2m)=1.
\]
This uses only modular powering. Since $4^7+3^7=49\cdot379$,
$x^{\pm1}=1\bmod49$. Lemma~\ref{le:table} makes both
$\alpha$ and $\beta$ zero modulo $2401$. If $d_0\mid N$,
then $T=2k\beta\bmod B$, proving the reduced formula since $B$
is odd. In particular $D_*\mid d_0$.
Finally, $18571=4^7+3^7$ divides $B$ and $x=1\bmod18571$.
The same four totals give $\beta=18375\bmod18571$.
As $\gcd(18375,18571)=49$, the additive order of this projection
of $\beta$ is 379. It divides $D_*$.
\end{proof}

\section{Least periods and counting up to rotation}

\begin{lemma}\label{le:neck}
For primitive gates of length $N>1$ with $\gcd(N,2m)=1$, the
encoded binary words have least period $28mN$. Two such words
are rotations precisely when their gates are rotations.
\end{lemma}
\begin{proof}
Let $J(7i+t)$ be the indicator of $W_i[t]=0$. As in \cite{Nero},
$J$ can be recovered from the sign sequence by testing for constancy
under repeated steps of $14m$ sign positions. Those steps preserve
the table and the alternating sign, and run through all residues
of the gate. A primitive gate of length greater than one takes both
values. The mask $J$ has period $7m=3^5 5^2 7^3$. For the three
possible prime divisors $p=3,5,7$, a shift of $7m/p$ changes the
mask at position $6,4,1$, respectively, from zero to one. Any
smaller least period would divide one of these shifts.

\pagebreak[4]
A translation taking one sign sequence to another therefore has
length $7mj$ for some integer $j$. At a constant slot we see that
$mj$ must be even. At the first slot of every group, $W_i[0]$
is nonzero, so the gates agree after translation by $mj$. Conversely,
every translation of the gate is realized by some even $j$ because
$\gcd(2m,N)=1$. For a period of a single sign sequence we need
$N\mid mj$, hence $2N\mid j$. Its least period is $14mN$.

An odd translation between paired binary words would force both
alignments to consist of complementary pairs. The bits would
alternate throughout, making the signs constant. This contradicts
the half-period sign reversal. Even translations give exactly the
sign translations, proving both claims.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:many}]
For the stated $N$, we have $\gcd(2m,N)=1$ since
$\gcd(11,2m)=1$. By Theorem~\ref{th:transfer}, exactly the gates
with $D_*\mid k$ give integral readings over the prescribed length.
By Lemma~\ref{le:neck}, each primitive gate necklace gives one cycle
of the required least period, and different necklaces give different
cycles. The state denominator exceeds one by Lemma~\ref{le:pair}.

For completeness, the exact number counted this way is
\[
 \frac1N\sum_{\substack{0\le k\le N\\D_*\mid k}}
          \sum_{a\mid\gcd(N,k)}\mu(a)\binom{N/a}{k/a}.
\]
Indeed, $a$-fold repetitions at weight $k$ are counted by
$\binom{N/a}{k/a}$ when $a$ divides both $N$ and $k$. Inversion
removes proper powers and each remaining orbit has size $N$.

For the asymptotic, let $\zeta$ be a primitive $D_*$-th root of
unity. Before imposing primitivity, the number of gates is
\[
 \frac1{D_*}\sum_{j=0}^{D_*-1}(1+\zeta^j)^N
  =\frac{2^N}{D_*}+O(\rho^N),\qquad
 \rho=2\cos(\pi/D_*)<2.
\]
There are at most $N2^{N/3}$ imprimitive words since $N$ is odd.
Now $D_*$ is fixed. Subtracting the imprimitive words in this count
and dividing by $N$ proves the assertion. The progression
$q=1+2ma$, $a\ge0$, already provides unbounded lengths.
\end{proof}

\section{The minimum number of powers}

The following observation allows a power to begin or end within
an encoded pair. No bound on the exponent of a power is needed.

\begin{lemma}\label{le:markers}
Mark $R$ positions in a cyclic binary word $s$. Suppose successive
marks have cyclic spacing at least $L$. For positive integers $T,c$,
assume that every mark $x$ satisfies
\[
                  s_x\ne s_{x+Tp}\qquad(1\le p\le c).
\]
If $(T+1)c\le L$, every factorization~\eqref{eq:cost} of cost
at most $c$ has at least $R$ powers.
\end{lemma}
\begin{proof}
Cut at the start of the chosen factorization. Two marks $x<y$
in the same piece $U^bE$ would have $y-x\ge L$. Put $p=|U|$.
Then $x+Tp+|E|\le y$, so both $x$ and $x+Tp$ lie in $U^b$.
Periodicity gives equal bits, a contradiction. Each piece thus
contains at most one mark, even if the mark is in the connector.
\end{proof}

\pagebreak[4]
\begin{proof}[Proof of Theorem~\ref{th:blocks}]
Use the gate $b=(+)^{6d}(-)^{5d}$ of length $N=11d$. There is a
unique cyclic transition from minus to plus, so $b$ is primitive.
As $D_*\mid d_0\mid d$, the weight $6d$ is divisible by $D_*$.
Theorem~\ref{th:transfer} and Lemma~\ref{le:neck} give the claimed
cycle.

There are $2mN$ groups of seven signs in the full binary period.
The gate makes $2m$ circuits, with $4m$ constant intervals altogether.
Within each interval the table and alternating sign repeat every
$2m$ groups, so $T=28m$ bits form a period. Each interval is longer
than $T$ since $d\ge d_0>2m$. Take full copies of a $T$-bit base
and put the remaining fewer than $T$ bits into the connector. This
costs less than $4m\cdot 2T=224m^2$.

Mark the first bit of the group immediately before each change of
the gate. Successive marks are separated by at least $70d$ bits.
Suppose $(T+1)\cost\le70d$. For $1\le p\le\cost$, moving $Tp$
bits from a mark advances $2mp$ groups, with $1\le2mp<5d$.
It crosses exactly the indicated change. The table position and
alternating sign agree, and the first slot depends on the gate
in every cell. Thus the first bit changes. Lemma~\ref{le:markers}
with $c=\cost$ forces $\ell\ge4m$. Finally $n=308md$,
so the asserted finite lower bound for $\ell<4m$ excludes
$\cost=o(n)$ along every unbounded subsequence.
\end{proof}

\subsection*{Scope and verification}
The fixed number $4m$ concerns the rectangular gates just used.
The exponential count allows arbitrary primitive gates satisfying
a weight congruence. It does not place all the counted words in
the same factorization class. The examples have nonintegral states
and leave the positive integer Collatz conjecture untouched.

The accompanying program recomputes Table~\ref{tab:seed}, the mask
witnesses and the small congruences. Separate checks compare the
readings with literal rotation sums and test factorizations on
smaller words. A local Lean extension of \cite{Nero} verifies the
rectangular infinite family and unboundedness. A separate Lean check
verifies the marker lemma and its numerical implication given the
spacing and disagreement hypotheses. The general denominator theorem,
the rotation count and the application of the marker hypotheses
are proved above without a claim of full formalization.

\subsection*{Human and AI contributions}
MoZiling8 chose the research direction and requested the audit,
prior-work review and publication. This work was primarily generated
by AI. OpenAI Codex (GPT-6) developed the extensions, wrote and ran
the checks, searched the literature and drafted the text. The original
counterexample is due to \source\ \cite{Nero}. The same AI system
performed the internal checks. No independent human verification or
peer review is claimed. The \href{https://github.com/MoZiling8/collatz-integral-readings/releases/tag/v1.0.0}{verification package}
includes the code, attribution and scope of the Lean checks.

\end{document}